\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Two witnesses for a quadratic extension with a complex place},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Two witnesses for a quadratic extension with a complex place}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let a quadratic extension of a totally real number field have
at least one complex place.
We transfer a polynomial representation to subrings of the
larger field with two more quantified variables.
The source must have ordinary integer witnesses on affirmative
inputs and a nonzero leading coefficient depending only on
the input.
Two Pell ordinates compare a code for the witnesses with
its conjugates, while opposite residues exclude zero on
every algebraic branch.
For orders in mixed signature quartic fields containing
a real quadratic field we obtain fourteen variables using
Sun's published input, or nine with the five-variable preprint.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
proved the general representation theorem over the integers.
Koymans and Pagano~\cite{KP22} proved undecidability for
infinite rings finitely generated over \(\Z\).
The variable cost depends on the construction.
Sun~\cite{Sun21} supplies ten unrestricted integers with
one nonvanishing condition. The preprint of Sun and
Xie~\cite{SX} supplies five unrestricted integers.
In the companion manuscript~\cite{Full56} the transfer
by two elliptic points adds three witnesses in a quadratic
step. We use the real places that become complex to reduce
this additional cost to two.

\begin{definition}
A representation of \(D\subseteq\mathbb N\) over a ring
\(A\) with \(n\) witnesses tests \(e\in D\) by existence
of a tuple in \(A^n\) satisfying a single integer polynomial
equation and any specified side condition.
A simultaneous representation uses the same polynomial for
all the indicated rings.
\end{definition}

\begin{restated}{th:fields82}
Let \(K\) be totally real and \(F/K\) quadratic, with \(F\)
not totally real. Let \(S\) be any finite set of rational primes,
possibly empty, and put \(A_L=\mathcal O_L[S^{-1}]\).
Suppose \(D\subseteq\mathbb N\) has the source representation
of Theorem~443.1 of~\cite{Full56} over \(A_K\). Only the hypotheses
on the source representation are imposed. In particular it has
\(n\ge1\) witnesses, positive degree in the last witness,
ordinary integer lifts at affirmative inputs,
and last leading coefficient \(d(e)\ne0\) depending only on
the input. A polynomial nonzero condition is allowed.
Then one effective integer polynomial with \(n+2\) witnesses
and no nonzero condition represents \(D\) over every unital
subring \(R\subseteq A_F\) with fraction field \(F\).
Each affirmative input has witnesses in \(R\cap\mathcal O_F\).
No elliptic curve hypothesis is needed.
\end{restated}

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3em,row sep=1.2em]
 {\Z:\ 10,\ x_{10}\ne0}\arrow[r,"{+2}"]&
 {\mathcal O_K:\ 12}\arrow[r,"{+2}"]&{R:\ 14}\\
 {\Z:\ 5}\arrow[r,"{+2}"']&
 {\mathcal O_K:\ 7}\arrow[r,"{+2}"']&{R:\ 9}
\end{tikzcd}
\caption{Two choices of integer input for orders in a quartic
extension of \(\Q\). The intermediate field \(K\) is real
quadratic and the top field has signature \((2,1)\).}
\label{fig:counts82}
\end{figure}

For example let \(K=\Q(\sqrt2)\) and \(F=\Q(\sqrt[4]{2})\).
The polynomial \(T^4-2\) is Eisenstein at two and has exactly
two real roots. In the upper row of Figure~\ref{fig:counts82}
we keep eleven witnesses, introduce two coordinates for the
Pell tests and use one coordinate for the terminal equation,
giving \(11+2+1=14\). For an example of the signs take
\(S=\varnothing,d=1\). The two moduli are \(5,9\), and
\(X=-19+45X_0\) gives \(1,-1\) in the two residue rings.
The height estimates and source representations used below
are from~\cite{Full56}.
\section[Two more witnesses in a nonreal quadratic step]{Opposite residues in a Pell quotient over a totally real base}
\label{sec:fields82}

For a quadratic extension of a totally real field with at least
one complex place, we save one of the three extra coordinates
in Theorem~443.1 of~\cite{Full56}. The two signs of a squared code
are useful here. We require the quotient of two Pell ordinates
to have opposite signs relative to the code at two coprime
moduli. This excludes a zero first ordinate, even on the
auxiliary algebraic branches. In the forward direction the
two signs are chosen by a rational integer index. No lifting
of an arbitrary element of a higher degree residue ring is needed.

\begin{theorem}\label{th:fields82}
Let \(K\) be totally real and \(F/K\) quadratic, with \(F\)
not totally real. Let \(S\) be any finite set of rational primes,
possibly empty, and put \(A_L=\mathcal O_L[S^{-1}]\).
Suppose \(D\subseteq\mathbb N\) has the source representation
of Theorem~443.1 of~\cite{Full56} over \(A_K\). Only the hypotheses
on the source representation are imposed. In particular it has
\(n\ge1\) witnesses, positive degree in the last witness,
ordinary integer lifts at affirmative inputs,
and last leading coefficient \(d(e)\ne0\) depending only on
the input. A polynomial nonzero condition is allowed.
Then one effective integer polynomial with \(n+2\) witnesses
and no nonzero condition represents \(D\) over every unital
subring \(R\subseteq A_F\) with fraction field \(F\).
Each affirmative input has witnesses in \(R\cap\mathcal O_F\).
No elliptic curve hypothesis is needed.
\end{theorem}

The previous two-coordinate transfer of Section~20 of~\cite{Full56}
uses a rational square of a Pell ordinate in a quadratic field
or a quartic CM field. Here that square need only belong to \(K\).
The mixed signature case includes nonnormal fields.

\subsection{Choosing the coefficient of the Pell equation}

Let \(\Sigma\) be the nonempty set of real places of \(K\)
which become complex in \(F\). Choose \(E\in\mathcal O_K\)
positive precisely at \(\Sigma\), negative at the remaining
real places and nonsquare in \(K\). Require it to be nonsquare
in every completion of \(F\) over \(S\). To see that these
requirements can be met, fix a place of \(K\) above \(S\).
Its local field has at least four square classes, by a
uniformiser and the unramified quadratic extension. At most
two classes become squares in one of the quadratic completions,
and in the split case both completions are the base local field.
Choose a class which stays nonsquare. Impose one more nonsquare
condition at a finite place of \(K\) outside \(S\) if necessary.
Weak approximation and multiplication by a rational integer
square to clear denominators give \(E\). The choices can also
be made by enumeration with real sign and local square tests.

\begin{lemma}\label{lem:pell82}
Fix an odd rational prime \(p\notin S\). For \(s,y\in A_F\) satisfying
\[
                    s^2-Ey^2=1,\qquad y\in p A_F ,
\]
one has \(y^2\in K\).
For each positive integer \(m\) there are
\(s,y\in\mathcal O_K\) satisfying the equation with
\(s\equiv1,\ y\equiv0\bmod m\) and \(y\ne0\).
\end{lemma}
\begin{proof}
The field \(K(\sqrt E)\) has real places over \(\Sigma\),
so it is distinct from \(F\). Let \(\sigma\) on
\(F(\sqrt E)\) extend the nontrivial automorphism of
\(F/K\) and fix \(\sqrt E\). Put \(\lambda=s+y\sqrt E\).
Both \(\lambda\) and its inverse are integral outside \(S\).
At places over \(S\) the extension obtained by adjoining
\(\sqrt E\) to \(F\) is nonsplit. Its involution preserves
the place and takes \(\lambda\) to its inverse. Thus
\(\lambda\) is a unit at every finite place.

At a place over \(\Sigma\), the two values of \(\lambda\)
related by \(\sigma\) are complex conjugates. At any other
infinite place both have absolute value one, since the
coefficients \(s,y\) are real there and \(E<0\).
Consequently \(\xi=\sigma(\lambda)/\lambda\) is a unit of
absolute value one at every infinite place. The condition
on \(y\) yields \(\lambda^2\equiv1\bmod p\) at all places
over \(p\). Thus \(\xi^2-1\) is an algebraic integer divisible
by \(p\) and bounded by two in every embedding. Its norm
forces it to vanish. From
\(4Ey^2=\lambda^2+\lambda^{-2}-2\) we get \(y^2\in K\).

The rank of the unit group of \(K(\sqrt E)\) exceeds that
of \(K\) by \(|\Sigma|\), by Dirichlet's unit theorem.
Thus there is a nontorsion unit of relative norm one.
Take a positive power congruent to one modulo
\(m\) times a positive integer carrying \(\mathcal O_{K(\sqrt E)}\)
into the order \(\mathcal O_K[\sqrt E]\).
Its two coefficients satisfy the required congruences.
The second is nonzero since the only norm-one elements of
\(K\) are \(\pm1\).
\end{proof}

\subsection{An equation using two ordinates}

\begin{proof}[Proof of Theorem~\ref{th:fields82}]
Write \(\mathbf u\) for the first \(n-1\) witnesses and
\(t_0\) for the last one. Use \(d=d(e)\) and the hidden
monic equation for \(w=dt_0\) of Section~443 of~\cite{Full56}.
Write \(I(e,\mathbf u,w)\) for the extra nonzero polynomial
evaluated at \(w/d\) and multiplied by a sufficient power
of \(d\), or \(I=1\) if there is no such condition.

Put \(P=\prod_{\ell\in S}\ell\) and define
\[
 c_1=1+4(Pd)^2,\qquad c_2=1+8(Pd)^2,\qquad c=c_1c_2.
\]
The two odd moduli exceed one, are coprime by
\(c_2=2c_1-1\), and are both prime to \(Pd\).
For the tuple \(\mathbf z=(w/d,\mathbf u)\), use
\[
            k=1+c\left(M^a+w/d+
                                  \sum_{i=1}^{n-1} u_i M^i\right).
\]
Here \(M=M(e,\mathbf u)\) is a nonvanishing integer polynomial
chosen independently of \(w\). For \(\mathbf u\in A_F^{n-1}\)
and \(w\in F\) satisfying its monic equation require
\[
              \mu_S(M)>4(1+\textstyle\sum_i h_0(z_i)).
\]
This uses the monic root bound and the multiplier construction
of Section~431 of~\cite{Full56}, including the height of \(d\).
Take \(a\) from Lemma~443.2 of~\cite{Full56} for the degree of \(F\).
Once \(w/d\in A_F\), the conclusion
\[
                         k^2\in K\ \Longrightarrow\ \mathbf z\in K^n
\]
holds by the proof of that lemma. Indeed the comparison of
two conjugate tuples uses only the multiplier inequality,
not the polynomial which produced the multiplier. Opposite
signs for \(k\) are impossible by reduction at a prime of
\(c_1\) outside \(S\). The particular ordering of the
digits makes any pole of \(w/d\) outside \(S\) a pole of \(k\),
since \(M\) is independent of this fraction and \(c\) is
prime to \(d\).

Take an odd prime \(p\notin S\). Use a second nonvanishing
integer polynomial \(W=W(e,\mathbf u)\), divisible by \(p\),
with
\[
                     \mu_S(W)>\log2+2h_0(k^2).
\]
As in Section~443 of~\cite{Full56} this holds for all the
roots just considered, by choosing \(W\) after fixing \(k\).
With visible coordinates \(Y_0,X_0\) put
\begin{equation}\label{eq:signs82}
          Y=WIY_0,\qquad X=1-4c_1+cX_0 .
\end{equation}
In particular \(X\equiv1\bmod c_1\) and
\(X\equiv-1\bmod c_2\). The intended tests are
\begin{equation}\label{eq:two82}
 Y\ne0,\qquad 1+EY^2,\ 1+EY^2X^2\ \text{are squares in }F,
               \qquad \frac{X^2-k^2}{Y}\in A_F .
\end{equation}

\smallskip\noindent
\emph{Recovery.}
Suppose these tests hold with \(w\in F\) and visible
coordinates in \(A_F\). The quotient forces \(k\) integral
outside \(S\), so \(w/d\in A_F\). Both square roots are
integral outside \(S\) by normality. Lemma~\ref{lem:pell82}
gives \(Y^2,(YX)^2\in K\), hence \(X^2\in K\).
At each place outside \(S\) the order of \(Y\) is unchanged
by conjugation over \(K\) in the normal closure because its
square is fixed. The congruence
\(k^2\equiv X^2\bmod Y\) therefore also holds there with
\(k^2\) replaced by any conjugate over \(K\). A nonzero
difference has height at least \(\mu_S(W)\), which is
impossible. Thus \(k^2\in K\). The tuple is in \(A_K^n\)
and \(I\ne0\), giving the original solution.

\smallskip\noindent
\emph{Lifting.}
Take ordinary integer witnesses for an affirmative input.
Then \(W,I,k\) are nonzero rational integers, the last
because \(k\equiv1\bmod c\). Choose an integer \(b\ge1\)
such that \(\Z+b\mathcal O_F\subseteq R\), using
Section~439 of~\cite{Full56}. Apply Lemma~\ref{lem:pell82} with
\(m=bc|WI|\) and write the resulting pair as \(s,Y\).
Thus \(Y_0\in b\mathcal O_K\). For a positive integer \(j\)
write
\[
      (s+Y\sqrt E)^j=s_j+YQ_j\sqrt E,\qquad
      Q_j=\sum_{\nu\ge0,\ 2\nu+1\le j}
        \binom j{2\nu+1}s^{j-2\nu-1}(EY^2)^\nu .
\]
Since \(s^2\equiv1\bmod Y^2\) and \(s\equiv1\bmod bc\),
\[
               Q_j^2\equiv j^2\bmod Y^2,\qquad
               Q_j\equiv j\bmod bc .
\]
At every rational prime below a divisor of \(Y\) take \(j\)
congruent to \(k\) or \(-k\) to sufficient precision to give
\(j^2\equiv k^2\bmod Y^2\) in \(\mathcal O_K\).
Use the plus sign at primes of \(c_1\), the minus sign
at primes of \(c_2\), and either sign elsewhere. The signs
are prescribed per rational prime, not per place of \(K\).
One can for example use the corresponding powers in
\(|N_{K/\Q}(Y)|^2\) and enlarge their exponents to include
\(c\). The Chinese remainder theorem gives \(j>0\).
Now \(X=Q_j\) has the two residues in \eqref{eq:signs82}.
In fact \(j\equiv1-4c_1\bmod c\), whence
\[
 X_0=\frac{X-1+4c_1}{c}\in\Z+b\mathcal O_K,\qquad
             \frac{X^2-k^2}{Y}\in Y\mathcal O_K
                                         \subseteq b\mathcal O_K.
\]
The two squares in \eqref{eq:two82} are \(s^2,s_j^2\).
This proves the required lift.

\smallskip\noindent
\emph{One terminal equation.}
Use hidden roots \(s_1',\ldots,s_4'\) consisting of \(w\),
a primitive integral generator \(\theta\) of \(F/\Q\) with
its minimal polynomial, and the two square roots in
\eqref{eq:two82} scaled by a fixed positive integer. The latter
clears the coefficient denominators of \(E\) expressed as
a rational polynomial in \(\theta\). The triangular equations
are monic. Use one last visible coordinate \(t\) and the
determinant of multiplication by
\begin{equation}\label{eq:pack82}
       d^2Y\left(t-\sum_{\nu=1}^4\mathcal L^\nu s_\nu'\right)
                        -d^2(X^2-k^2)
\end{equation}
in their finite free algebra. Both terms are polynomials
with integer coefficients. Here \(\mathcal L=Y_0 L_0\)
with \(L_0\) a height multiplier in
\(e,\mathbf u,Y_0,X_0\) as in \cite[(1216)]{Full56}.

On any branch with \(Y=0\), vanishing would imply \(X=k\)
or \(X=-k\). In the first case reduction at any prime over
\(c_2\) gives \(-1=1\), and in the second case a prime over
\(c_1\) gives \(1=-1\). These reductions are valid before
recovering \(w\) in \(F\), since its monic equation gives
integrality outside \(S\) and \(d\) is a unit at these primes.
Thus \(Y\ne0\), in particular \(Y_0\ne0\). The separation
argument of Section~443 of~\cite{Full56} applies. The hidden
roots and \((X^2-k^2)/Y\) have heights bounded by a fixed
effective multiple of one plus the sum of the heights of the
arguments of \(L_0\). Any conjugation over \(F\) changing a
hidden root would, by subtraction, make \(\mathcal L\) a
root of a nonzero polynomial of bounded degree with these
height bounds up to constants. The extra factor \(Y_0\) costs
at most \(h_0(Y_0)\) in the lower bound for the height, so
choosing \(L_0\) sufficiently large excludes this possibility.

Consequently the hidden entries belong to \(A_F\). Restore
the intended \(\theta\) by an automorphism of \(F\), working
in \(A_F\) as in Section~439 of~\cite{Full56}. The quotient
is integral outside \(S\) by \eqref{eq:pack82}, and recovery
applies. Conversely all hidden roots in the intended lift
are integral and \(Y_0\in b\mathcal O_K\). Thus the
translation and the quotient both belong to \(b\mathcal O_F\),
giving \(t\) in that same ideal. There are
\(n-1+2+1=n+2\) visible witnesses.
\end{proof}

\begin{corollary}\label{cor:mixed82}
Let \(F\) be a quartic field of signature \((2,1)\)
with a real quadratic subfield. One polynomial represents
each computably enumerable subset of \(\mathbb N\)
simultaneously over all the rings \(R\) in
Theorem~\ref{th:fields82}, with ten witnesses under the
source assumptions of Theorem~315.3 of~\cite{Full56}.
Over all orders in \(F\), nine witnesses suffice using
the five-variable input of~\cite{SX}, and fourteen suffice
using only the published input~\cite[Theorem~1.1(ii)]{Sun21}.
\end{corollary}
\begin{proof}
Use respectively the eight-witness source of
Theorem~431.1 of~\cite{Full56} over the real quadratic subfield,
or the seven- and twelve-witness sources of
Corollary~20.3 of~\cite{Full56} with \(S\) empty. Use the same
degree preparation as in Corollary~439.2 of~\cite{Full56}.
These sources have ordinary integer lifts. Apply
Theorem~\ref{th:fields82}. In particular this reduces the
corresponding bounds of Corollary~443.3 of~\cite{Full56}
in this signature.
\end{proof}

\subsection{Common equations in families}

\begin{corollary}\label{cor:family82}
Suppose in Theorem~\ref{th:fields82} that
\(\operatorname{Aut}_{\Q}(K)\) is trivial. Fix a nonempty
set \(\Sigma\) as above, and fix \(E\) with the specified
signs, nonsquare in \(K\) and at the places of \(K\) over \(S\).
One polynomial with \(n+2\) witnesses works simultaneously
for all quadratic extensions \(F/K\) inducing \(\Sigma\)
in which \(E\) remains nonsquare at all places over \(S\).
It works over all unital \(R\subseteq A_F\) with
\(K\subseteq\operatorname{Frac}R\).
\end{corollary}
\begin{proof}
Take a primitive integral generator of \(K\) in place of
the generator of \(F\) in \eqref{eq:pack82}. Any copy of
\(K\) inside \(F\) equals \(K\), since the composite of
two totally real fields is totally real, whereas \(F\)
is not and \([F:K]=2\). The automorphism hypothesis
therefore fixes this generator uniquely in \(F\).
All the height bounds are uniform with degree \(2[K:\Q]\).
For lifting one need only choose \(b\) with
\(\Z+b\mathcal O_K\subseteq R\), since all the intended
entries are now in \(K\). Such an integer exists by the
full lattice argument applied to the fraction field of
\(R\), which is either \(K\) or \(F\).
\end{proof}

For example one may take \(K\) generated by a root of
\(Z^3-4Z+1\), which is irreducible by the rational root
test and has positive nonsquare discriminant \(229\).
Thus \(K\) is totally real with trivial automorphism group.
For empty \(S\), fixing any one place of \(K\) to become
complex gives an infinite family of mixed signature
extensions in this assertion. Indeed one may take
\(F=K(\sqrt{r\delta})\) with \(\delta\in K^\times\)
negative precisely at that place, and \(r\) varying over
rational primes unramified in \(K\) away from \(\delta\).
Their square classes are distinct by valuations. This
example concerns a transfer from a given source over \(K\).

\subsection{A common equation for CM extensions}

\begin{corollary}\label{cor:cm82}
Keep the totally real field \(K\), the set \(S\), and the
source representation in Theorem~\ref{th:fields82}.
There is a single effective polynomial with \(n+2\)
witnesses valid simultaneously over every unital subring
of \(A_F\) for every CM quadratic extension \(F/K\)
in which the primes of \(K\) above \(S\) are nonsplit.
It is also valid over every unital subring of \(A_K\).
All affirmative instances have ordinary integer witnesses.
For \(S=\varnothing\) the family includes all CM extensions
with real subfield \(K\).
\end{corollary}
\begin{proof}
Use the positive nonsquare rational integer
\(E=1+(8P)^2\). It is a square in every \(\Q_p\)
for \(p\in S\), by Hensel's lemma, including at two.
Use this \(E\) directly, omitting \(\theta\) and its
equation. For the lift take \(b=1\) and ordinary integer
Pell solutions congruent to the identity modulo \(c|WI|\).
These exist by the classical Pell theorem and a finite
matrix period. Every coordinate, including the last, is
then a rational integer.

For recovery let \(\sigma\) be complex conjugation on
\(F(\sqrt E)\), including the case \(\sqrt E\in K\).
For \(\lambda=s+y\sqrt E\) as in Lemma~\ref{lem:pell82},
the quotient \(\sigma(\lambda)/\lambda\) again has absolute
value one at all infinite places. At a prime above \(S\)
complex conjugation fixes the place. Indeed it fixes
\(K(\sqrt E)\), whose completions there are the original
base completions, and the step to \(F(\sqrt E)\) is
nonsplit there by hypothesis. Thus the quotient is a unit
also at these places, even if \(\lambda\) is not.
The same norm argument proves \(\sigma(\lambda)^2=\lambda^2\).
It follows that \(y^2\in F\) is fixed by complex conjugation,
so belongs to \(K\). This is the only change in recovery.
All bounds use only the common degree \(2[K:\Q]\).
Over \(A_K\) itself one can run recovery directly, since
the two squares \(Y^2,X^2\) already belong to \(K\).
\end{proof}

The finite tests in \path{checks/check_fields82.py} use
\(K=\Q(\sqrt2)\) and \(F=\Q(\sqrt[4]{2})\).
Put \(Y=945(\sqrt2-1)^9\), \(s=1-\sqrt2\,Y^2\),
\(E=-2\sqrt2+2Y^2\). Then \(E\) is negative where
\(\sqrt2>0\) and positive at the other real place.
With \(c_1=5,\ c_2=9,\ b=7\), the example uses \(j=26\)
and \(k=410401\) to test the lifting step alone.
The two Pell ordinates are genuinely quadratic. The tests check their opposite residues and
the clearing of a nontrivial order conductor.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}